\ifdefined\pdftrailerid\pdftrailerid{}\fi
\documentclass[11pt,a4paper]{article}

\usepackage[T1]{fontenc}
\usepackage[english]{babel}
\usepackage{lmodern,mathtools,amssymb,amsthm}
\usepackage[top=24mm,bottom=24mm,left=25mm,right=25mm,headheight=14pt]{geometry}
\usepackage[expansion=false]{microtype}
\usepackage{xcolor,fancyhdr}
\definecolor{ink}{RGB}{17,62,94}
\definecolor{link}{RGB}{11,83,103}
\usepackage[colorlinks,linkcolor=ink,citecolor=link,urlcolor=link,
            bookmarksnumbered=true,bookmarksopen=false,pdfdisplaydoctitle=true]{hyperref}
\usepackage{bookmark}
\newcommand{\printdoi}[1]{\href{https://doi.org/#1}{doi:\,\nolinkurl{#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:\,\nolinkurl{#1}}}
\hypersetup{pdftitle={Separating the Turán numbers of K(3,3) and K(4,4)},pdfauthor={Bernardo Quintero}}
\newtheorem{thm}{Theorem}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newcommand{\F}{\mathbf F}
\newcommand{\PP}{\mathbf P}
\title{Separating the Turán numbers of $K_{3,3}$ and $K_{4,4}$}
\author{Bernardo Quintero\quad
  \href{https://orcid.org/0009-0001-4667-150X}{\small ORCID 0009-0001-4667-150X}}
\date{\small 30 December 2026}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\ex}{ex}
\newcommand{\Nm}{\mathrm N}
\newcommand{\ce}{\gamma}
\newcommand{\ko}{K_{4,4}}
\newcommand{\kt}{K_{3,3}}
\begin{document}
\maketitle
\begin{abstract}
The classical lower bound for the Turán number of $\ko$ comes from
graphs that already exclude $\kt$. We construct $\ko$-free graphs
with a fixed positive proportion more edges than any $\kt$-free graph
of the same order, for infinitely many orders. Specifically,
\[
 \limsup_{n\to\infty}\frac{\ex(n,\ko)}{n^{5/3}}
 \ \ge\ \sqrt[3]{\frac{432}{3125}}=0.517064\ldots\,.
\]
We put two systems of neighbourhoods on the affine cone over an
elliptic quadric in characteristic two. Each excludes $\kt$ on its
own. In the only nontrivial mixed case, the four conditions reduce
to two linearly independent binary quartics. This improves the
classical coefficient at exponent $5/3$. Whether the exponent can
be increased remains open.
\end{abstract}

\section{How much does a fourth vertex buy?}

Write $\ex(n,H)$ for the maximum number of edges in a simple graph
on $n$ vertices containing no copy of $H$. Brown's construction~\cite{B}
and Füredi's upper bound~\cite{F} give
\begin{equation}\label{eq:class}
 \ex(n,\kt)=\bigl(\tfrac12+o(1)\bigr)n^{5/3}.
\end{equation}
See also Füredi and Simonovits~\cite[Section~3.5]{FS}.
Every $\kt$-free graph is $\ko$-free. This gives the familiar
lower bound for $\ex(n,\ko)$, recorded for example by Ball
and Pepe~\cite[Section~1]{BP}. Can one gain a fixed proportion of the
edges by allowing $\kt$?

\begin{thm}\label{th:main}
There is an explicit sequence of $\ko$-free graphs of orders
$n\to\infty$ with $(\ce+o(1))n^{5/3}$ edges, where
\[
 \ce=\frac{3/4}{(5/4)^{5/3}}.
\]
In particular,
$\limsup_{n\to\infty}\ex(n,\ko)/\ex(n,\kt)\ge 2\ce>1.034$.
\end{thm}

The Kővári--Sós--Turán bound~\cite{KST} gives
$\ex(n,\ko)=O(n^{7/4})$. Even the question whether
$\ex(n,\ko)/n^{5/3}$ tends to infinity remains open.
The improvement here concerns the leading coefficient in a lower
bound, along a sequence. In comparison, the improvement over Brown
in the projective norm graph of Alon, Rónyai and Szabó~\cite[Theorem~1]{ARS}
concerns the lower-order term for $\kt$. Their quotient graphs
$H_r(q,3)$ exclude $K_{3,2r^2+1}$~\cite{ARS}. For $r\ge2$ this
guarantee alone does not exclude $\ko$.

The starting point is a regular $\kt$-free graph on roughly $q^3$
vertices, of degree $q^2$. Call these vertices the core. A new vertex
with $q^2$ neighbours in the core contributes as many edges as its
degree, whereas each edge of the core was counted twice in the degree
sum. This pays for the increase in the number of vertices, provided
we can keep adding such vertices without creating a $\ko$.

Copying the old neighbourhoods would fail. Two core vertices with
four common neighbours, together with their two copies, would
already give the forbidden graph. Instead we use a permutation of
the rows of the adjacency matrix that keeps the two systems of
neighbourhoods apart in the following sense.

\begin{thm}\label{th:matrix}
Let $q=2^m$ with $m\ge1$ and $M=(q-1)(q^2+1)$. There is a symmetric
zero-diagonal $M\times M$ matrix $C$ with entries in $\{0,1\}$ and
row sum $q^2$, and a row permutation $\pi$, such that $C$ has no
all-one $3\times3$ submatrix and
\[
                 [\,C\ \ \pi C\,]
\]
has no all-one $4\times4$ submatrix.
\end{thm}

Section~\ref{sec:systems} constructs both systems. A single power
map relates them. Section~\ref{sec:mixed} proves Theorem~\ref{th:matrix}
by parametrising the common neighbours of two core vertices.
Section~\ref{sec:count} derives Theorem~\ref{th:main} and gives
balanced and rectangular bipartite bounds.

\section{Two tests on the same cone}\label{sec:systems}

Let $q=2^m$ with $m\ge1$, and write
\[
 k=\F_q\ \subset\ E=\F_{q^2}\ \subset\ F=\F_{q^4}.
\]
We view $F$ as a four-dimensional space over $k$ and also as a
plane over $E$. Write $\bar z=z^q$ for conjugation in $E$ and
$\Nm(z)=z\bar z$ for its norm to $k$. For $A,X\in F$ put
\[
 L_A(X)=\Tr_{F/E}(A^{q^2}X),\qquad
 B(A,X)=\Tr_{E/k} L_A(X)=\Tr_{F/k}(A^{q^2}X).
\]
The first test will ask for the trace of $L_A(X)$ to equal one,
the second for its norm to equal one. Both tests are symmetric in
$A,X$, since $L_A(X)=A^{q^2}X+AX^{q^2}$.

\subsection{The vertex set}

The alternating form $B$ is the polar form of
\[
 Q(X)=\Tr_{E/k}(X^{q^2+1}).
\]
Indeed $Q(A+X)=Q(A)+Q(X)+B(A,X)$. The trace pairing of a finite
field extension is nondegenerate, so $B$ is nondegenerate. Let
\[
 U=\{X\in F^*:Q(X)=0\}.
\]
In characteristic two, the kernel of $\Tr_{E/k}$ is $k$. Thus $U$
is the inverse image of $k^*$ under the norm $F^*\to E^*$, a
multiplicative group of order $M=(q^2+1)(q-1)$. A \emph{direction}
means a one-dimensional $k$-subspace. We call a vector null if $Q$
vanishes on it.

\begin{lem}\label{lem:cone}
Each one-dimensional $E$-subspace of $F$ contains exactly one null
direction. Two nonzero null vectors orthogonal under $B$ have the
same direction.
\end{lem}

\begin{proof}
For $D\ne0$ and $\lambda\in E$ the norm of $\lambda D$ to $E$ is
$\lambda^2D^{q^2+1}$. Squaring permutes both $E$ and $k$, so the
nonzero solutions of $\lambda^2D^{q^2+1}\in k^*$ form one coset of
$k^*$ in $E^*$.

Suppose $X,Y\in U$ and $B(Y,X)=0$. The element $z=X/Y$ has norm
$z^{q^2+1}\in k^*$ to $E$. Its trace $z+z^{q^2}$ to $E$ also lies
in $k$, since $Y^{q^2+1}(z+z^{q^2})=L_Y(X)\in k$.
It follows that $z$ satisfies a quadratic over $k$, so $z\in E$.
Now $z^2=z^{q^2+1}\in k$, whence $z\in k$.
\end{proof}

\subsection{Trace and norm}

Take rows and columns indexed by $U$. Define two matrices by
\begin{equation}\label{eq:tests}
 C_{X,A}=\mathbf 1_{\{B(A,X)=1\}},\qquad
 C'_{X,A}=\mathbf 1_{\{\Nm(L_A(X))=1\}}.
\end{equation}
In particular $C$ has zero diagonal. There are $q^2+1$ null
directions. For a fixed $A\in U$, the trace test selects one
vector from each of the $q^2$ directions other than that of $A$,
by Lemma~\ref{lem:cone}. This proves the degree assertion.

\begin{lem}\label{lem:pure}
The matrix $C$ has no all-one $3\times3$ submatrix. The matrix $C'$
is obtained from $C$ by permuting its rows and columns.
\end{lem}

\begin{proof}
Two trace columns with distinct proportional labels $A,A'$ have
no common row, since both right-hand sides equal one. Three labels in
different directions are linearly independent over $k$. Indeed,
for two of them $A,A'$ we have
$Q(aA+bA')=abB(A,A')$, which is nonzero if $a,b\in k^*$.

The three equations $B(A_i,X)=1$ therefore cut out an affine line
$X_0+tY$ with $Y\ne0$. The restriction of $Q$ is a polynomial
of degree at most two. If it vanished identically, $X_0$ and $Y$
would be orthogonal null vectors, and hence proportional. This is
impossible since $B(A_1,X_0)=1$ and $B(A_1,Y)=0$. Thus at most
two points on the line belong to $U$.

For the second assertion, expanding the product gives the identity
\begin{equation}\label{eq:power}
 \Nm(\Tr_{F/E} Z)=(Z+Z^{q^2})(Z^q+Z^{q^3})
                  =\Tr_{F/k}(Z^{q+1}).
\end{equation}
As $q$ is even, $q+1$ is coprime to both $q-1$ and $q^2+1$.
Consequently $\phi(X)=X^{q+1}$ permutes $U$ and
$C'_{X,A}=C_{\phi(X),\phi(A)}$.
\end{proof}

Set $(\pi C)_{X,A}=C_{\phi(X),A}$. This is $C'$ with its columns
reordered, so it has the same row sums and forbidden submatrices.

The norm test alone has a classical description. Let
$H=\ker(\Nm:E^*\to k^*)$. As $|H|=q+1$ is coprime to $M$, the
elements of $U$ represent the $H$-orbits on $F^*$ exactly once.
In dual $E$-bases the nondegenerate pairing $L_A(X)$ is a dot
product. Thus, up to separate relabellings, $C'$ is the incidence
matrix of Füredi's quotient construction~\cite{FQ} with subgroup $H$,
as used by Livinsky~\cite[Section~2]{L} for $\kt$, before any
deletion of loops. The point here is how this matrix and $C$ fit
together on the same rows.

\section{Four common rows would force proportionality}\label{sec:mixed}

A set of four columns of $[\,C\ \ C'\,]$ containing three of one
kind cannot have four common rows, by Lemma~\ref{lem:pure}. Fix
two trace columns with distinct labels $A,A'$ and two norm columns
with distinct labels $J,J'$. We show that they have at most three
common rows. Labels belonging to different systems may coincide.

\subsection{The conic for the two trace columns}

We may assume that $A,A'$ are not proportional. Put
\[
 D=A+A',\qquad h=Q(D)=B(A,A')\ne0,\qquad P(X)=B(A,X).
\]
Both trace equations hold precisely when
\begin{equation}\label{eq:trace}
             X\in H=D^\perp,\qquad P(X)=1,
\end{equation}
where orthogonality refers to $B$. The common rows are therefore
the null directions of $H$ on which $P$ is nonzero, each scaled
to have $P=1$. We choose coordinates that make one of the
linear forms a square on this conic.

Let $w=L_D$. Then $H=\{X:w(X)\in k\}$ and $\ker w=ED$,
since $w$ is a nonzero $E$-linear form vanishing on $D$.
Choose $T\in U\cap ED$ using Lemma~\ref{lem:cone}. We have
\begin{equation}\label{eq:PT}
                          P(T)\ne0.
\end{equation}
Otherwise $T$ would be orthogonal to both $A$ and $A'$, forcing
them into the same direction.

The radical of $B$ on $H$ is $kD$ by nondegeneracy on $F$.
Since $T$ is null and $Q(D)\ne0$, we have $T\notin kD$.
We can therefore choose $R\in H$ with $B(T,R)=h$. Adding $(Q(R)/h)T$ to $R$
preserves this pairing and makes $Q(R)=0$. The vectors $T,D$
span $ED$ over $k$, and $R\notin ED$ since $B(T,ED)=0$.
In the basis $T,D,R$ of $H$ we obtain
\[
              Q(xT+yD+zR)=h(xz+y^2).
\]
Thus the null directions in $H$ are parametrised without repetition
by
\begin{equation}\label{eq:param}
 X(s,t)=s^2T+stD+t^2R,\qquad (s:t)\in\PP^1(k).
\end{equation}
Indeed, if $x\ne0$ we may set $x=1$ and $z=y^2$, and $x=0$ gives
the remaining point. On this conic $w(X(s,t))=w(R)t^2$ with
$w(R)\in k^*$. This double zero will separate two of the
coefficients of a quartic.

\subsection{The two norm columns}

Choose an $E$-linear form $u$ such that $(w,u)$ is an $E$-coordinate
system on $F$. In the rest of the proof the same letters $w,u,P$
denote the binary quadratics obtained by substituting
\eqref{eq:param}. A bar on a polynomial acts on its coefficients
alone. Thus $f\bar f$ evaluated on $k^2$ gives the norm of the value
of $f$. We work with formal polynomials, including when $q$ is small.

\begin{lem}\label{lem:basis}
The following five binary quartics form a basis over $E$:
\begin{equation}\label{eq:basis}
               w^2,\quad wu,\quad w\bar u,\quad u\bar u,\quad P^2.
\end{equation}
\end{lem}

\begin{proof}
The restriction of $u$ to $ED$ is an isomorphism onto $E$.
Consequently $a=u(T)$ and $b=u(D)$ are linearly independent over
$k$. The coefficient of $s^3t$ in $u\bar u$ is
\[
                a\bar b+b\bar a\ne0,
\]
since equality would give $a/b\in k$. The same expression is
the determinant of the coefficients of $s^2,st$ in $u,\bar u$,
as we are in characteristic two. Together with $w=w(R)t^2$,
these two quadratics therefore form a basis of binary quadratics.

It follows that the first three forms in \eqref{eq:basis} span
all quartics divisible by $t^2$. Modulo this space only the
coefficients of $s^4$ and $s^3t$ matter. In $P^2$ they are
$P(T)^2\ne0$ and zero, respectively. In $u\bar u$ the second is
nonzero, as just seen. This proves independence.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:matrix}]
For a parameter pair with $P\ne0$, the common row of the trace
columns is $X(s,t)/P(s,t)$. The norm test for $J$ on this row
becomes the vanishing of the binary quartic
\[
                    f_J=L_J\overline{L_J}-P^2,
\]
where $L_J$ too is evaluated at $X(s,t)$. Write
$L_J=\alpha w+\beta u$ as linear forms on $F$. Since $\bar w=w$
on the parametrised conic, in the basis
\eqref{eq:basis} the coefficient vector of $f_J$ is
\begin{equation}\label{eq:coeff}
       \bigl(\Nm(\alpha),\,\bar\alpha\beta,\,
             \alpha\bar\beta,\,\Nm(\beta),\,-1\bigr).
\end{equation}
In particular $f_J$ is nonzero. If $f_J$ and $f_{J'}$ were
proportional, the last coordinate would make them equal.
The first four coordinates then determine $L_J$ up to a scalar
of norm one. Indeed, if $\beta\ne0$, the third coordinate divided
by the fourth gives $\alpha/\beta$, and the fourth determines
$\beta$ up to such a scalar. If $\beta=0$, then $\alpha\ne0$
since $L_J\ne0$, and the first coordinate suffices.

The map $J\mapsto L_J$ is $E$-linear and injective by
nondegeneracy of the trace pairing for $F/E$. Thus $J'=\lambda J$
with $\lambda\in E^*$ and $\Nm(\lambda)=1$.
But $\lambda=J'/J$ belongs to $U$ as well. Its order would
divide both $q+1$ and $M$, so $J'=J$, a contradiction.

Four distinct common rows would give four distinct common
projective roots of $f_J,f_{J'}$. Both quartics would then be
multiples of the product of the same linear factors, one for
each root, including $t$ if $(1:0)$ occurs. The resulting
proportionality contradicts \eqref{eq:coeff} for $J\ne J'$.
\end{proof}

\section{Counting edges}\label{sec:count}

\begin{prop}\label{prop:finite}
For $q=2^m$, $m\ge1$, $M=(q-1)(q^2+1)$ and every integer
$0\le r\le M$,
\[
            \ex(M+r,\ko)\ \ge\
            \left(\frac M2+r\right)q^2+\left\lfloor\frac r2\right\rfloor .
\]
\end{prop}

\begin{proof}
Use $C$ as the adjacency matrix of the core. Select any $r$
columns of $\pi C$ and make each the neighbourhood in the core of
a new vertex. Add a matching of size $\lfloor r/2\rfloor$ among
the new vertices. This gives the stated edge count.

If one side of a $\ko$ lies entirely in the core, its eight
vertices give an all-one $4\times4$ submatrix in
$[\,C\ \ \pi C\,]$. If both sides contain new vertices, each side
contains exactly one of them since their induced graph is a
matching together with at most one isolated vertex. The remaining
six vertices give a $\kt$ in the core. Theorem~\ref{th:matrix}
excludes both possibilities.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:main}]
Take $q=2^m$ and let $m\to\infty$. If $r/M\to x\in[0,1]$, then
$q^2/M^{2/3}\to1$ and the number of edges just constructed divided
by $(M+r)^{5/3}$ tends to
\[
       g(x)=\frac{1/2+x}{(1+x)^{5/3}},\qquad
       g'(x)=\frac{1-4x}{6(1+x)^{8/3}}.
\]
The maximum is $g(1/4)=\ce$ and $\ce^3=432/3125>1/8$.
In fact the coefficient $\ce$ is attained or exceeded at every
order $5s$ with $s=(M+1)/4$ and $q\ge4$. Here $s$ is an integer
since $M+1=q(q^2-q+1)$. Take $r=s+1$ so $M+r=5s$.
As $4s\le q^3$, the edge count is at least
$3s q^2\ge 3s(4s)^{2/3}=\ce(5s)^{5/3}$.
Equation~\eqref{eq:class} gives the comparison with $\kt$.
\end{proof}

There are whole intervals of orders with a gain. For example,
$g(1/8)$ and $g(3/8)$ both exceed $0.51$, and $q^2>M^{2/3}$.
For every power of two $q\ge2$, $\ex(n,\ko)>0.51n^{5/3}$ for every integer
$9M/8\le n\le11M/8$. The ratio of successive values of $M$ tends
to eight, so these intervals leave gaps.

\subsection{Bipartite bounds}

Write $z_j(a,b)$ for the maximum number of ones in an $a\times b$
matrix with no all-one $j\times j$ submatrix. Füredi's bound
\cite{F}, in the form of \cite[eq.~(5)]{N} with the two parts
interchanged, gives
\begin{equation}\label{eq:furedi}
 z_3(a,b)\le a b^{2/3}+3b^{4/3}+3a.
\end{equation}

\begin{cor}\label{cor:rect}
With $M$ as in Proposition~\ref{prop:finite},
\[
 \limsup_{n\to\infty}\frac{z_4(n,n)}{n^{5/3}}\ge2\ce,\qquad
 z_4(a,2M)\ge2aq^2\quad(1\le a\le M).
\]
In particular
\[
 \liminf_{m\to\infty}\frac{z_4(M,2M)}{z_3(M,2M)}\ge 2^{1/3},
 \qquad q=2^m.
\]
\end{cor}

\begin{proof}
Use the adjacency matrix of each graph in Theorem~\ref{th:main}.
It has two ones per edge. An all-one square cannot have a label in
common between its rows and columns because the diagonal is zero.
This proves the balanced bound. For the rectangle, take any $a$
rows of $[\,C\ \ \pi C\,]$. Each row contains $2q^2$ ones. The last
assertion follows from \eqref{eq:furedi} and $M\sim q^3$.
\end{proof}

\paragraph{Two questions.}
Can one obtain a constant larger than $1/2$ for all sufficiently
large orders? The use of characteristic two above is substantial.
It makes the power map a permutation and gives the double zero
in the conic parametrisation. A second question is whether a
different permutation of the same core could support a third
system of neighbourhoods, still with no all-one $4\times4$
submatrix. With three systems one would also have to control
four columns distributed as $2+1+1$.

\paragraph{Formal verification.}
The accompanying Lean~4.34.1 project proves Theorem~\ref{th:matrix}
in coordinates over the base field. It also proves
Proposition~\ref{prop:finite}, the subsequence and comparison bounds
of Theorem~\ref{th:main} and the bipartite bounds of
Corollary~\ref{cor:rect}. The comparison uses a direct proof of
the upper estimate for $\kt$. The supplement explains how the
coordinate argument differs from the field tower used here.

\paragraph{Disclosure.}
AI assisted with the construction, the proofs, their formalisation,
the finite checks and the exposition.


\begin{thebibliography}{ARS}
\bibitem[ARS]{ARS}
N.~Alon, L.~Rónyai and T.~Szabó,
Norm-graphs: variations and applications,
\emph{J. Combin. Theory Ser. B} \textbf{76} (1999), 280--290.
\printdoi{10.1006/jctb.1999.1906}.

\bibitem[BP]{BP}
S.~Ball and V.~Pepe,
Asymptotic improvements to the lower bound of certain bipartite
Turán numbers,
\emph{Combin. Probab. Comput.} \textbf{21} (2012), 323--329.
\printdoi{10.1017/S0963548311000423}.
\href{https://web.mat.upc.edu/simeon.michael.ball/nokayfivefive.pdf}{Author manuscript}, p.~2.

\bibitem[B]{B}
W.~G.~Brown, On graphs that do not contain a Thomsen graph,
\emph{Canad. Math. Bull.} \textbf{9} (1966), 281--285.
\printdoi{10.4153/CMB-1966-036-2}.

\bibitem[F]{F}
Z.~Füredi, An upper bound on Zarankiewicz' problem,
\emph{Combin. Probab. Comput.} \textbf{5} (1996), 29--33.
\printdoi{10.1017/S0963548300001814}.

\bibitem[FQ]{FQ}
Z.~Füredi, New asymptotics for bipartite Turán numbers,
\emph{J. Combin. Theory Ser. A} \textbf{75} (1996), 141--144.
\printdoi{10.1006/jcta.1996.0067}.

\bibitem[FS]{FS}
Z.~Füredi and M.~Simonovits, The history of degenerate (bipartite)
extremal graph problems, in \emph{Erd\H os Centennial},
Bolyai Soc. Math. Stud. \textbf{25} (2013), 169--264.
\printdoi{10.1007/978-3-642-39286-3_7}. Preprint \arxiv{1306.5167}.

\bibitem[KST]{KST}
T.~Kővári, V.~T.~Sós and P.~Turán, On a problem of K.~Zarankiewicz,
\emph{Colloq. Math.} \textbf{3} (1954), 50--57.
\printdoi{10.4064/cm-3-1-50-57}.

\bibitem[L]{L}
I.~Livinsky, A construction for bipartite Turán numbers,
preprint (2021). \arxiv{2101.06726}.

\bibitem[N]{N}
V.~Nikiforov, A contribution to the Zarankiewicz problem,
\emph{Linear Algebra Appl.} \textbf{432} (2010), 1405--1411.
\printdoi{10.1016/j.laa.2009.10.040}. Preprint \arxiv{0903.5350}.

\end{thebibliography}
\end{document}